\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,graphicx,fancyhdr,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,68,93}
\usepackage[pdfencoding=auto,colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Excluding free Maxwell and Dirac fields in a six-flavor QCD construction},pdfauthor={Luka Buttigan}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\one}{\mathbf{1}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\qsrc}[2]{\href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/blob/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7/proof/YM/#1.lean}{#2}}
\newcommand{\reviewlink}[2]{\href{https://github.com/yang-mills-group/QCD/blob/9b2971888b9d525431bdb398ae2cb3ac33bf28e5/#1}{#2}}
\newcommand{\sourcevolume}{\href{https://github.com/yang-mills-group/OpenAI-informal-20261115}{\emph{Continuum Yang--Mills theory}}}
\newcommand{\licensecredit}{\par\smallskip\noindent\small
Copyright 2026 Luka Buttigan. Distributed under the
\href{https://creativecommons.org/licenses/by-nc-nd/4.0/}{Creative Commons Attribution-NonCommercial-NoDerivatives 4.0 International License (CC BY-NC-ND 4.0)}.\par}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\gauge}{\mathcal G}
\newcommand{\Wick}{\mathcal P}
\newcommand{\slsh}[1]{\gamma\mathbin{\cdot}#1}
\newcommand{\QCD}{\mathsf Q}

\newcommand{\rng}{\operatorname{ran}}
\newcommand{\Sym}{\operatorname{Sym}}

\begin{document}
\thispagestyle{plain}
\begin{flushleft}
{\sffamily\bfseries\fontsize{20}{23}\selectfont Excluding free Maxwell and Dirac fields\\[2pt] in a six-flavor QCD construction\par}
\medskip
{\large Luka Buttigan}\hfill 20 December 2026\par
\small Independent researcher\quad
\href{mailto:luka.buttigan@outlook.com}{luka.buttigan@outlook.com}
\end{flushleft}

\noindent\textbf{Abstract.}
Could the continuum correlations in the archived six-flavor QCD
construction come from free gauge fields and six free Dirac triplets?
We construct the seven separately conserved free stress tensors in the
class used by the Yang--Mills group. Explicit two-particle tests
distinguish them even after taking color singlets and removing the
vacuum term. This gives a direct contradiction with stress uniqueness.
We then allow the free fields to be relabeled by arbitrary finite
singlet Wick polynomials. Two- and three-point functions still rule out
the identification. Of 4054 independent
field directions, probes built from the unit and quark bilinears
can reach 4033 in the free theory and at least 4042 under the
archived conditions. The result
holds in every phase specified by the construction. At each fixed bound
on the polynomial fields, finitely many separated measurements suffice,
uniformly over the six free masses. We use the stress and short-distance
properties of the archived theorem as inputs.

\section{The comparison requested by the Yang--Mills group}\label{sec:question}

Two systems that do not interact can conserve momentum separately.
The free gluons have their own stress tensor, and so does each free
quark flavor. To apply this observation to a proposed construction of
quantum chromodynamics (QCD), one has to answer two questions. Do those
seven tensors belong to the precise class tested by the construction?
Can they still be distinguished if the only available fields are color
singlets?

The assessment of 25 November 2026 leaves this comparison open
\cite{review}. Its accompanying test \cite{group} proves an implication.
If there are two conserved tensors with suitable separating measurements,
the stipulated uniqueness of stress is impossible. The test also gives
a control with constant fields. The missing step is to supply the actual
free fields and the measurements. Proposition~\ref{prop:seven}
does this by preparing a pair of particles in one sector at a time.
The free-field test works even if some masses vanish or coincide.
Corollary~\ref{c:detector} gives a separate check at one fixed
physical distance, using the divergence of twenty tensor fields.

There is a second question. Suppose we receive tables of correlation
functions with the field names removed. What if the seven free tensors
have been assigned to complicated expressions outside the class that
was tested? Our main result addresses this freedom.

\begin{theorem}[Free comparison]\label{th:main}
Fix a system satisfying \code{YM.Massive.TheoryAt} in
Ref.~\cite{archive}. Take the ensemble or any one of its specified
phases. No assignment of its fields through engineering dimension four
to finite local color-singlet Wick polynomials of eight free Maxwell
strengths and six free Dirac triplets reproduces the reflected pairs
and triples in Sec.~\ref{sec:measure}. The assignment may mix dimensions
and particle content. No identification of flavor, charge conjugation,
derivatives or stress tensors is required.
\end{theorem}

A field has one image at all spacetime points. Reflection of a measured
field is represented by reflection of its image. We allow all
nonnegative finite free masses. The test uses the singlets of one
diagonal global $\SU(3)$, acting on the eight strengths by the adjoint
representation and on each spinor by the defining representation.
This is the conventional free comparison for the invariant labels in
Ref.~\cite{archive}. The theorem concerns equality of local measurements.
It leaves open comparisons that change localization or hide additional
unobserved systems.

\paragraph{What is used from the construction.}
Write $W_d$ for the physical field space through dimension $d/2$.
The integer subscript is twice the engineering dimension. We call the
archived hypotheses $\QCD$. We use their exact formulation at revision
\code{53f81ca}, in particular the following facts.
\begin{itemize}
\item The $W_d$ are increasing finite-dimensional subspaces of one
space of fields. Derivatives of fields are derivatives of all separated
moments. Time reflection reverses words and applies an antilinear
adjoint $\Theta$ to their fields. Reflection positivity holds, and each
nonzero field has strictly positive reflected two-point function at
some positive time.
\item A stress candidate is a symmetric array with entries in $W_8$,
even in fermion parity, even under charge conjugation, neutral under the
six flavor phases, covariant under the spin lifts of signed axis
permutations, and conserved. The candidate space is exactly
\begin{equation}
                 \CC T+\CC\,\delta\one ,
       \qquad (\delta\one)_{ab}=\delta_{ab}\one .
 \label{eq:unique}
\end{equation}
The two terms are independent. This is
\qsrc{Massive/Target/Physics}{\code{Physics.Stress.unique}}.
\item At a common sequence of radii $r_k\to0$, isomorphisms $X_{k,d}$ from the massless free symbol
spaces to $W_d$ give the short-distance comparison described in
Sec.~\ref{sec:uv}. They are allowed to depend on both indices.
\end{itemize}
The direct seven-tensor test uses only the candidate and uniqueness
conditions. The proof with unknown field identifications uses the
additional hypotheses. Neither argument derives \eqref{eq:unique} from
the renormalization group estimates. In particular we leave open the
relative-error question in the separate informal audit of
Sec.~109 \cite{informal,audit}.

The distinction between the total and partial QCD stresses also
appears in work on their renormalization and matrix elements
\cite{dalla,tanaka}. Our question is whether a specified set of separated
measurements could admit an exact free description. We do not assume
conformal invariance or draw conclusions about scattering.

\section{Seven conserved tensors and seven tests}\label{sec:seven}

Use Euclidean indices $1,\ldots,4$, with time last, and Hermitian
Clifford matrices $\{\gamma_a,\gamma_b\}=2\delta_{ab}$. Denote the
free Maxwell strengths by $F^A$, $1\le A\le8$, and the quark fields
by $\psi_i$, $1\le i\le6$. All products at one point in this section
are normal products. Repeated color indices are contracted. In particular
the tensor for flavor $i$ sums over its three colors.

\begin{prop}[Conventional fields]\label{prop:seven}
With the usual engineering filtration, flavor action, signed rotations
and derivatives, the free singlet fields supply the seven candidates
and seven probes in \reviewlink{checks/StressSpec.lean}{\code{SeparateStressSectors}}
of Ref.~\cite{group}. The probes vanish on $\delta\one$ and their
matrix on the seven candidates is the identity.
\end{prop}
\begin{proof}
The candidates are the Maxwell tensor $T^g$ and the six Dirac tensors
$T^i$,
\begin{align}
 T^g_{ab}&=\sum_{A,c}:F^A_{ac} F^A_{bc}:
       -\frac{\delta_{ab}}4\sum_{A,c,d}:F^A_{cd}F^A_{cd}: ,
       \label{eq:g}\\
 T^i_{ab}&=\frac14:\bar\psi_i
       (\gamma_a\overleftrightarrow{\partial_b}
        +\gamma_b\overleftrightarrow{\partial_a})\psi_i: .
       \label{eq:q}
\end{align}
The arrow means the derivative on the column minus the derivative on
the bar. We keep the massive trace. Each expression is symmetric,
neutral, even and of dimension at most four. The Clifford action
transforms each gamma index as a vector. Charge conjugation preserves
the adjoint metric. On a vector bilinear it contributes a minus sign
and interchanges the derivative placements, giving a second minus sign.

We give conservation and nonvanishing in the same variables.
Write a derivative on a plane wave as multiplication by
$p=(\ii\mathbf k,-E)$, with $E^2=|\mathbf k|^2+m^2$.
We use the complex bilinear dot product, so $p^2=m^2$.
First take two photons in one common color with amplitudes $F,G$ and
momenta $p,q$. Their polarized coefficient in \eqref{eq:g} is
\[
 U_{ab}=\sum_c(F_{ac}G_{bc}+G_{ac}F_{bc})
              -\frac{\delta_{ab}}2\sum_{c,d}F_{cd}G_{cd}.
\]
Transversality kills the first term on contraction with $p_a$.
Multiplying the Bianchi identity by $G_{ac}$ and interchanging $a,c$
gives
\[
       \sum_{a,c}p_aG_{ac}F_{bc}
          =\frac{p_b}2\sum_{a,c}G_{ac}F_{ac}.
\]
The same calculation for $q$ proves conservation. For a test use
\[
 p=(0,0,\ii,-1),\qquad q=(0,0,-\ii,-1),\qquad
 F=p\wedge e_1,\qquad G=q\wedge e_2 .
\]
Then $U_{12}=2$.

For a Dirac pair of flavor $i$, set $m=m_i$ and write $B$ for the
column times the row, allowing linear combinations. The equations
are $(\slsh{q})B=-m B$ and $B(\slsh{p})=mB$.
Their simultaneous solutions are the tensor product of the column and
row solution spaces, as is seen by choosing complements.
Put $J_a=\Tr(\gamma_a B)$. Then
\[
 V_{ab}=\tfrac14[J_a(q_b-p_b)+J_b(q_a-p_a)] .
\]
Cyclicity of trace gives $(p+q)\cdot J=0$, and
$(p+q)\cdot(q-p)=0$. These are exactly the two terms in its divergence.
To test the $12$ entry, let $h=\sqrt{1+m^2}$ and take
\[
 p=(-\ii,0,0,-h),\quad q=(\ii,0,0,-h),\quad
 B=(\slsh{q}-m)\gamma_2(\slsh{p}+m).
\]
The Clifford relations give $J_2=-8(1+m^2)$ and
$V_{12}=-4\ii(1+m^2)$. In particular this test also works at zero mass.

These computations apply to the free fields themselves. Expanding
a normal product into modes gives the displayed coefficients, with
both frequency signs for the field identities. The nonzero tests use
ordinary nonzero spatial momenta. Project a matched color pair onto
the singlet by averaging over color. Its pairing with an invariant
field is unchanged. Equivalently one can sum over matched colors and
divide by their number. The coefficients vary continuously on small
patches of these shells, so wave packets supported on the patches
still distinguish the sectors. All other sectors vanish on that pair,
as does the identity tensor. Normalizing the seven nonzero readings
gives the claimed probes. They extend linearly from this span if
necessary.
\end{proof}

The seven columns are independent modulo $\delta\one$. Already two
would contradict \eqref{eq:unique}. This verifies the premise of the
review's stress test for a conventional free interpretation. It does
not yet rule out moving the free tensors outside $W_8$ by changing field
coordinates. We resolve that issue below.

\section{What can be measured without naming the stresses?}\label{sec:measure}

Here is the test in operational terms. Choose a basis of $W_8$
starting with one of $W_6$. Use two small fields to probe a third
field. Then use ordinary two-point correlations to see which additional
directions can be reached from those probes. Only the ranks of the
resulting matrices matter. In particular we need no recipe for measuring
a divergence.

Write $S$ for the selected kernel, $t=e_4$ and
\begin{equation}
 H_x(v,w)=S(\Theta v(0),w(x)),\qquad G=H_t,\qquad
 G(v,A_x w)=H_x(v,w) .\label{eq:two}
\end{equation}
Here and below $\Theta v(0)$ means the field $(\Theta v)(0)$.
The first slot is antilinear. Allow all nonzero rational $x\in\QQ^4$.
A star on a matrix will mean the adjoint for $G$.

\begin{lemma}\label{l:positive}
$H_{s t}$ is positive definite at every $s>0$ on every level.
\end{lemma}
\begin{proof}
Reflection positivity for single fields at times $a,b>0$ and
translation invariance give, for $f(s)=H_{s t}(v,v)$,
\[
 f(2a)\ge0,\qquad |f(a+b)|^2\le f(2a)f(2b).
\]
If $f(s)=0$, it vanishes on $(s/2,\infty)$. Iterating gives
vanishing at every positive time, contrary to faithfulness unless
$v=0$. Polarization gives Hermiticity.
\end{proof}

Define $V_0\subset W_8$ to be the span of the representing vectors
$L(y,z;u,w)$ in
\begin{equation}
 G(v,L(y,z;u,w))=S(\Theta v(0),u(y),w(z)),\qquad u,w\in W_6 .
 \label{eq:three}
\end{equation}
Use all positive rational dilations of these seven pairs,
\begin{equation}
 (t,2t),\qquad (t+e_a,2t),\qquad(t,2t+e_a)
 \quad (1\le a\le3).
 \label{eq:shapes}
\end{equation}
The right sides include the unit in either or both small slots.
All three locations are distinct. Iterate
\begin{equation}
 V_{j+1}=V_j+\sum_{x\in\QQ^4\setminus\{0\}}
           (A_xV_j+A_x^*V_j),\qquad R_j=\dim V_j .
 \label{eq:rank}
\end{equation}
The sum denotes the linear span. This is the elementary subspace
iteration used in tests of reachability \cite{kalman}, here with a
family of matrices and their adjoints. To implement one round, solve
linear systems with the same positive matrix $G$ and append columns.
A change of basis preserving the nested spaces leaves every $R_j$
unchanged.

\begin{theorem}[Rank separation]\label{th:rank}
For the conventional free singlet spaces through dimensions three and
four, $R_j=4033$ for all $j\ge0$. Under $\QCD$, for the ensemble and
each specified phase,
\[
                 R_0\ge4033,\qquad R_9\ge4042 .
\]
Finitely many rational positions in \eqref{eq:two}--\eqref{eq:shapes}
suffice for this separation, with a common choice across these phases
and all free masses.
\end{theorem}

The ranks concern measurements within a space of dimension 4054.
For orientation, the free count is
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Field type & Through three & Through four\\
\midrule
Unit &1&1\\
Quark bilinear & $36\cdot16$ & $36\cdot16$\\
Quark bilinear with one independent derivative &0&$36\cdot 6\cdot16$\\
Two gauge strengths &0&21\\
\midrule
Total &577&4054\\
\bottomrule
\end{tabular}
\end{center}
The two fields in \eqref{eq:three} see no gauge quadratic in the free
theory. The issue is why at least nine of these missing directions
must be accessible in the interacting construction. We prove this
without identifying a particular nonzero mixed correlation in advance.

\section{Free fields and the short-distance input}\label{sec:uv}

\paragraph{Free comparison space.}
Let $\Wick_m$ consist of finite singlet Wick polynomials of the
fields in Sec.~\ref{sec:seven} and their finite derivatives, at one
point. Put weights $2,3/2,1$ on a curvature, a spinor or bar, and a
derivative, respectively. Scalar coefficients, including masses, have
weight zero. Write $\Wick_{m,\le h}$ for the filtered space and
$\Wick_0^{(h)}$ for the homogeneous massless space of weight $h$.
The free vacuum is the tensor product of the usual Gaussian Maxwell
and Dirac vacua restricted to singlets. Equivalently its separated
functions follow by Wick contraction, with no contraction internal
to a single insertion. We use the ordinary reflected adjoint. It
reflects tensor and derivative indices, conjugates coefficients and
reverses order, exchanging spinors and bars with $-\gamma_4$ in
the convention of Ref.~\cite{archive}.

\paragraph{Which massless space occurs in the theorem?}
The label definition in
\qsrc{Massive/Target/Labels}{\code{Labels.lean}} takes invariants
under simultaneous color transformations before reduction.
In \qsrc{Massive/Target/Wick}{\code{Wick.lean}} the free symbol is
the image after the linear Maxwell and slash equations are imposed.
For the Maxwell part the radial potential
$A_b(x)=\int_0^1 s x^a F_{ab}(sx)\dd s$ recovers a closed
curvature, degree by degree, by the Bianchi identity. Conversely
$x^a A_a=0$ fixes the radial representative. The additional equation
is co-closure. Thus the quotient uses exactly the closed, co-closed
curvature jets. For spinors solve the Dirac equation for
$\partial_4\psi$ and the bar equation for $\partial_4\bar\psi$.
Repeated substitution leaves arbitrary spatial derivatives of the
initial spinors and bars, with no further relations. Indeed these
initial Taylor coefficients recursively determine a solution jet.
This works for all six masses. Each use of a mass in the recursion
lowers weight by one. Symmetric products of the bosonic jets and
exterior products of the spinor jets therefore have the massless
algebra as their associated graded algebra. Compact color averaging
lifts invariant classes to invariant representatives. This identifies
the graded free spaces with the symbols in the archive.

For the counts above, an isolated curvature jet has no invariant
color component. A quark and bar have one color contraction, and a
pair of adjoints has just the invariant metric. This follows by
irreducibility and Schur's lemma \cite{fh}. The center excludes a
two-quark singlet. Three spinors already cost $9/2$. For a bilinear
there are $4^2$ spin entries and $6^2$ ordered flavor pairs. Place
a spatial derivative on either of the two letters. The six independent
curvatures in one color give $\dim\Sym^2\CC^6=21$ quadratics after
color contraction. Call their span $\gauge$. It is orthogonal to the
unit and to all quark terms in every free two-point form in
\eqref{eq:two}.

\paragraph{Exact input on moving field bases.}
By \qsrc{Massive/Target/Physics}{\code{Bases.Content}} and
\code{Bases.Comparison} there are positive $r_k\to0$ and
isomorphisms
\[
 X_{k,d}\colon \Wick_{0,\le d/2}\longrightarrow W_d .
\]
They intertwine the specified symmetries and adjoints, and take unit
to unit. For any fixed list of distinct points $x_i$, any list of
levels $d_i$ and symbols $v_i$ at those levels,
\begin{equation}
 S\big((X_{k,d_i}v_i)(r_k x_i)\,:\,1\le i\le n\big)
       \longrightarrow S_0\big(v_i(x_i)\,:\,1\le i\le n\big).
 \label{eq:match}
\end{equation}
$S_0$ is the massless Wick functional. Its time-reflected form
$G_0$ at distance one is positive definite by the
\code{detects} clause. With $g$ and $q$ the massless symbols of
\eqref{eq:g} and the sum of \eqref{eq:q}, the orientation clause
\code{total} reads componentwise
\begin{equation}
             -r_k^4 X_{k,8}^{-1} T\longrightarrow g+q .
 \label{eq:stresslimit}
\end{equation}
The archive gives the convergence after applying a fixed frame. A
linear isomorphism on a finite-dimensional subspace has continuous
inverse there. Each phase has \eqref{eq:match} on the same sequence
by \qsrc{Massive/Target/Wightman}{\code{Vacua.Decomposes.compare}}.
We use mixed levels $8,6,6$ in \eqref{eq:match}. We never identify
$X_{k,6}$ with a restriction of $X_{k,8}$.

\begin{lemma}[Free scaling and detection]\label{l:scaling}
In the normal form just described, lift each homogeneous symbol of
weight $h$ to the corresponding massive field multiplied by $r^h$.
Denote this map on any finite set of levels by $D_{r,m}$. At positions
$r x_i$ the lifted free separated functions converge to $S_0$ as
$r\downarrow0$. At each positive time the massive reflected form is
positive definite on these free polynomials.
\end{lemma}
\begin{proof}
For the Dirac propagator the change of spatial momentum
$\mathbf p\mapsto\mathbf p/r$ replaces the mass by $r m_i$ after
including the field powers. A spatial derivative contributes
$\ii\mathbf p$ in these variables, and a time derivative contributes
a signed energy. For a fixed positive time gap the spin projectors
are bounded and the exponential $\exp(-|\mathbf p|\Delta t)$
controls every polynomial. This proves convergence by dominated
convergence. Equivalently one can differentiate the massive Euclidean
propagator away from zero. For any fixed pair of distinct points one
may rotate the separation to have a positive time component before
differentiating. Maxwell contractions scale exactly. Wick expansion
is finite. The same proof gives continuity at finite, possibly zero,
masses on every bounded set of parameters.

In the free mode representation the form at time $s>0$ is the norm
squared of the creation amplitudes multiplied by
$\exp(-s E_{\rm tot}/2)$ on each particle sector, including the
vacuum. This follows by moving the annihilation operators across
the product, with the bosonic symmetrization and the fermionic
antisymmetrization. Thus if it vanishes at one time it vanishes at
all positive times. But for a field with highest nonzero symbol
$v_h$, multiplication of its diagonal form at $s$ by $s^{2h}$
gives in the limit $G_0(v_h,v_h)>0$. This also rules out extra
null relations among these Wick fields after passage to separated
measurements.
\end{proof}
\section{Seven configurations detect all quark directions}\label{sec:sevenpoints}

The crucial point in the count is that derivatives on either member of
a bilinear can be resolved using two ordinary bilinears at separated
points. In the equal-flavor case the two orientations of a fermion
loop have to be added before testing its rank.

\begin{lemma}\label{l:quark}
In the massless theory the orthogonal complement of the probes
\eqref{eq:three} at just the seven pairs \eqref{eq:shapes}, with no
further dilations, is exactly $\gauge$.
\end{lemma}
\begin{proof}
The unit in both small slots first removes the constant term.
The adjoint is an involution preserving the quark and Maxwell spaces,
so it is enough to test the first field after taking its adjoint.
For an ordered pair of flavors $j,i$ write its possible quark piece
at the origin in spatial normal form as
\[
 :\bar\psi_j M\psi_i:
 +\sum_{a=1}^3
 \left(:\bar\psi_j N_a\partial_a\psi_i:
        +:(\partial_a\bar\psi_j) P_a\psi_i:\right).
\]
There are seven arbitrary complex $4\times4$ matrices here.
Take the right insertions $:\bar\psi_i A\psi_l:(y)$ and
$:\bar\psi_l B\psi_j:(z)$, with $l$ distinct from both other
flavors when $i\ne j$, and $l=i$ when $i=j$. They isolate the
chosen piece. There are no same-point contractions.

Put $D(v)=\slsh{v}/|v|^4$, $Y=y/|y|^2$, $Z=z/|z|^2$ and
$K=D(y-z)$. Suppressing a common nonzero color and propagator
factor and the common loop sign, the forward contraction is
\begin{align}
 &\Tr(AKBR(y,z)),\qquad R(y,z)=D(z)H(Y,Z)D(-y), \nonumber\\
 &H(Y,Z)=M+L(Y)+C(Z),\label{eq:spin}\\
 &L(Y)=\sum_{a=1}^3 N_a(4Y_a-\gamma_a\slsh{Y}),\qquad
 C(Z)=\sum_{a=1}^3(4Z_a-\slsh{Z}\gamma_a)P_a .\nonumber
\end{align}
For example, the derivative on the column gives
$\partial_a D(-y)D(-y)^{-1}=4Y_a-\gamma_a\slsh{Y}$, where
$\partial_a D$ denotes differentiation in its argument. The
derivative on the bar differentiates the other end of $D(z)$.
Directly from \eqref{eq:spin},
\begin{equation}
 \sum_{b=1}^4 L(e_b)\gamma_b=0,\qquad
 \sum_{b=1}^4\gamma_b C(e_b)=0 .
 \label{eq:gamma}
\end{equation}
The maps determine the original coefficients. For instance
$4N_a=L(e_a)-L(t)\gamma_4\gamma_a$ and
$4P_a=C(e_a)-\gamma_a\gamma_4 C(t)$.

\paragraph{Different flavors.}
Only the forward contraction occurs. Since $A,B$ are arbitrary
and $K$ is invertible, vanishing implies $H(Y,Z)=0$. Subtract
the first sample from each of the others. This gives
$L(e_a)=L(t)$ and $C(e_a)=C(t)/2$. The two gamma sums in
\eqref{eq:gamma} now involve invertible Clifford matrices, since
a nonzero real vector has invertible slash. Hence $L=C=0$, and
$M=0$.

\paragraph{Equal flavors.}
The reverse contraction is $\Tr(B(-K)A R(z,y))$. Vanishing for all
$A,B$ says
\[
        KBR(y,z)=R(z,y)BK \quad\text{for all }B .
\]
Multiply on the two sides by $K^{-1}$ and use the scalar
commutant of the full matrix algebra. This gives
$R(y,z)=R(z,y)=\lambda K$, with $\lambda$ depending on the sample.
Upon stripping the two outer propagators the correct relation is
\begin{equation}
 H(Y,Z)=H(Z,Y)\in\CC\,\slsh{(Y-Z)} .
 \label{eq:diag}
\end{equation}
Indeed $\slsh{z}\,\slsh{(y-z)}\,\slsh{y}$ and
$\slsh{y}\,\slsh{(y-z)}\,\slsh{z}$ both equal
$|y|^2\slsh{z}-|z|^2\slsh{y}$. This equality is important for
the sign of the reverse loop.

The differences $Y-Z$ span $\RR^4$, already from the first four
samples. Thus $L=C$. Write $L_b=L(e_b)$.
The three types of samples in \eqref{eq:shapes} give scalars
$u,v_a,w_a$ satisfying
\begin{align*}
 M+\tfrac32 L_4&=u\gamma_4,\\
 u\gamma_4+\tfrac12(L_a-L_4)&=v_a\gamma_a,\\
 u\gamma_4+\tfrac15 L_a-\tfrac1{10}L_4&=w_a(3\gamma_4-\gamma_a).
\end{align*}
Eliminating $L_a$ gives
\[
 \tfrac1{10}L_4+\tfrac35 u\gamma_4+\tfrac25v_a\gamma_a
              = w_a(3\gamma_4-\gamma_a).
\]
Since this holds for all three $a$, $L_4=h\gamma_4$, all $w_a$
are equal to $w$, and $v_a=v=-5w/2$. Now
$L_a=(h-2u)\gamma_4+2v\gamma_a$. The first identity in
\eqref{eq:gamma} gives $h=2u$ and $6v+h=0$, by independence of
the scalar and two-form Clifford components. The last display
then requires $3w=4u/5$, whereas $w=2u/15$. Hence $u=0$ and all
seven matrices vanish. The pure gauge space is invisible by Wick
independence, which proves the assertion.
\end{proof}

\paragraph{Independent finite check.}
With unit matrix entries as probes for $A,B$, each block has 112 rows
and $7\cdot256$ columns. The file \code{seven\_pairs.py} differentiates
the propagators directly and performs elimination over two prime
fields. It records the selected columns, in order, and the following
determinants of square submatrices after the common factors specified
above are suppressed.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Prime & Image of $\ii$ & Different flavors & Equal flavors\\
\midrule
101 & 10 & 68 & 59\\
1009 & 469 & 599 & 625\\
\bottomrule
\end{tabular}
\end{center}
All denominators used are invertible. Nonvanishing in either reduction
certifies nonvanishing in characteristic zero for the indicated
Clifford realization. This check is independent of the elimination
in \eqref{eq:diag}.

\begin{cor}\label{c:start}
The free rank is 4033 at every round. Under $\QCD$, $\dim V_0\ge4033$.
\end{cor}
\begin{proof}
For finite free masses, apply Lemma~\ref{l:scaling} to the seven
configurations at a common small scale with the two right fields
lifted at level six and the left at level eight. A nonzero
$4033$-row minor of the massless test persists. Changing the bases
or raising the left index by $G^{-1}$ does not change rank. In the
free theory $\gauge$ is orthogonal to the probes and reduces every
$A_x$, since both $G$ and $H_x$ are block diagonal. This bounds all
ranks by $4054-21$.

For $\QCD$, use \eqref{eq:match} on the same minor. Rational scales
suffice by continuity at each nonzero scale, even if $r_k$ is
irrational. Equivalently a finite-dimensional span is closed and
already contains the columns at every real scale.
\end{proof}
\section{How conservation forces nine more directions}\label{sec:projection}

Let $U\subset V_0^\perp$ be any subspace preserved by all $A_x$ and
$A_x^*$, and let $P$ be its $G$-orthogonal projection. The point of
using the adjoints in \eqref{eq:rank} is that $P$ commutes with every
$A_x$. Consequently
\begin{equation}
                 H_x(v,Pw)=H_x(Pv,w)\qquad (v,w\in W_8)
 \label{eq:self}
\end{equation}
at all nonzero real $x$ by continuity. In general $P$ need not
commute with spacetime symmetries or derivatives.

\begin{lemma}\label{l:div}
The array with entries $P T_{ab}$ is conserved as a field identity.
Its average over the candidate symmetries is a candidate.
\end{lemma}
\begin{proof}
Fix $b$ and set $D_b=\sum_a\partial_a(P T_{ab})\in W_{10}$.
Differentiate \eqref{eq:self} in the second position, with
$w=T_{ab}$, and sum over $a$. Conservation of $T$ gives
\[
             S(\Theta v(0),D_b(x))=0,\qquad v\in W_8 .
\]
This test has only a level-eight field in the first slot. To test
$D_b$ against its own reflection, first take $v=P T_{ab}$.
By translation the resulting equality holds with $0,x$ replaced by
any two different points $y,x$. Conjugate the zero using
\qsrc{Massive/Target/Euclidean}{\code{Fields.Euclidean.conjugate}}.
Reflection reverses the word and $\Theta^2=1$. As the reflected
positions again range over all distinct pairs, this gives
\[
             S(\Theta D_b(y),(P T_{ab})(x))=0 .
\]
Differentiate in the second position again, in direction $a$, and
sum. Lemma~\ref{l:positive} at level ten now gives $D_b=0$.
This step requires no extension of $P$ to level ten.

Use the simultaneous action on fields and tensor indices. For a
signed coordinate matrix $R$ with lift acting by $\rho(R)$, send
$Y_{ab}$ to
$\sum_{i,j}R_{ai}R_{bj}\rho(R)Y_{ij}$. The divergence transforms
as a vector. To see the required derivative rule on fields,
differentiate the ensemble covariance at a separated slot, apply
the chain rule and test the difference with its own reflected
field. Faithfulness makes the resulting identity an equality of
fields. This also shows that charge conjugation, flavor and parity
commute with derivatives. These assertions about field operations
use the \emph{ensemble}, for which the archive gives the symmetries
in \code{Fields.Scaling} and \code{Fields.Euclidean}. They apply
to the same fields when $P$ was obtained in a single phase.

Write $\mathcal A$ for averaging over these transformations. At
level eight this is a finite average. Indeed the only possible
flavor characters are trivial and $u_i u_j^{-1}$ for $i\ne j$,
so independent sign flips already project onto full neutrality.
Charge conjugation inverts flavor, and the action on the even
level-eight symbols factors through the coordinate group. These
relations follow from the explicit label actions transported by
$X_{k,8}$. Equivalently, on bilinears charge conjugation is
transpose conjugated by the charge matrix, commuting with the
orthogonal action on Clifford tensors. On the gauge contraction
it acts trivially. The averaged array
$Z=\mathcal A(PT)$ is still symmetric and conserved, and now
satisfies every other candidate condition.
\end{proof}

\begin{lemma}\label{l:invisible}
Every such $U$ has dimension at most twelve.
\end{lemma}
\begin{proof}
Set $X_k=X_{k,8}$ and $P_k=X_k^{-1}PX_k$.
By \eqref{eq:self} these are orthogonal projections for the
positive forms $H_{r_k t}(X_k\,\cdot,X_k\,\cdot)$, which converge
to $G_0$. In a fixed basis the smallest eigenvalues are bounded
away from zero and the largest are bounded above. Thus $P_k$ are
bounded. On a subsequence they converge to a $G_0$-orthogonal
projection $P_\infty$ of the same rank, by continuity of trace.

In \eqref{eq:three} put $v=P X_k v_0=X_kP_kv_0$ and use the
other two fields in their level-six frames at positions $r_k y,r_k z$.
These triples vanish since $U\perp V_0$. Equation \eqref{eq:match}
applies also to convergent input vectors by finite dimensionality.
Lemma~\ref{l:quark} now gives
\begin{equation}
                      \rng P_\infty\subset\gauge .
 \label{eq:gonly}
\end{equation}
In particular $P_\infty q=0$ componentwise.

By Lemma~\ref{l:div} and \eqref{eq:unique} there are fixed numbers
$c,d$ with $Z=cT+d\delta\one$. Apply $-r_k^4 X_k^{-1}$ to this
identity. The unit term vanishes in the limit. Equivariance and
\eqref{eq:stresslimit} give, using the same notation for the
average on symbols,
\begin{equation}
               \mathcal A(P_\infty g)=c(g+q).
 \label{eq:average}
\end{equation}
The left side is pure gauge. The quark part $q$ is nonzero by the
massless test of Sec.~\ref{sec:seven}. Hence $c=0$.

We still have to exclude cancellation in the average. At time one
the reflected metric on $\gauge$ is invariant under every signed
axis permutation, including those exchanging space and time.
Indeed double differentiation of the free Green function
$1/(4\pi^2|x|^2)$ gives
\begin{equation}
 \av{F^A_{ab}(x) F^B_{cd}(0)}
 =\frac{\delta_{AB}}{\pi^2 |x|^4}
    (I_{ac}I_{bd}-I_{ad}I_{bc}),\qquad
 I_{ac}=\delta_{ac}-2x_ax_c/|x|^2 .
 \label{eq:maxwell}
\end{equation}
At $x=t$ the matrix $I$ is precisely the reflection already applied
to the first slot. The two Wick pairings on quadratic fields
therefore give the ordinary symmetric-square metric up to a common
positive factor. Only this restricted metric is needed. With
$(g,Y)=\sum_{a,b}G_0(g_{ab},Y_{ab})$, tensor covariance of $g$
and \eqref{eq:average} imply
\[
    0=(g,\mathcal A(P_\infty g))=(g,P_\infty g)
       =\sum_{a,b}\|P_\infty g_{ab}\|_{G_0}^2 .
\]
Thus every component of $g$ is in the kernel of $P_\infty$.

The six off-diagonal entries $g_{ab}$, $a<b$, have disjoint
monomial supports. To test a diagonal relation
$\sum_a u_a g_{aa}=0$, turn on just one curvature $F_{ij}$ in
one color. This gives
$u_i+u_j=\tfrac12\sum_a u_a$ for every pair. All $u_a$ are
equal, giving just the trace relation. The diagonal monomials
are squares and do not occur off the diagonal. Thus $g$ spans
nine dimensions in $\gauge$, and \eqref{eq:gonly} gives
$\dim U\le21-9=12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rank}]
If the iteration ever stops growing, the orthogonal complement of
the resulting space is a subspace $U$ as above. The dimension at
stabilization is therefore at least $4054-12=4042$. Starting at
4033 or higher, either it stabilizes or it gains at least one
dimension in each round. Nine rounds suffice.

A nonzero minor of the resulting column matrix uses finitely many
positions and only inverses of $G$. Choose one such minor for each
phase. The same minor works on an open neighborhood by continuity
of the separated functions and invertibility of $G$. The phase
space is compact, so a finite union of these lists suffices. Add a
list for the ensemble. The free \emph{upper} bound holds for every
sublist independently of all masses. This proves finite separation.
The argument supplies existence of a common list, without computing
a numerical $4042$-row minor of the interacting theory.
\end{proof}

For the ensemble each fixed nonzero minor also persists at sufficiently
late finite regulators. Choose representatives of the finitely many
fields by the quotient maps, including the reflected entries.
The coverage and uniform convergence clauses of
\code{Fields.Scaling} approximate the finitely many separated
correlations on the same extraction. Matrix inversion near $G$ and
the determinant are continuous. This observation gives no lattice
spacing estimate and requires no finite-cutoff stress identity.
\section{Allowing arbitrary finite Wick polynomials}\label{sec:free}

We next show why the rank test still applies when the proposed free
representatives can have arbitrarily high dimension. The key
observation is that two measurements of the same matrix at different
distances determine the total weight of its leading symbols.

\begin{lemma}[Recovering a level]\label{l:recover}
Suppose the reflected two-point data at positive times for $W_d$,
$d=6$ or $8$, agree under a linear map $J$ with those of finite free
singlet polynomials. One may also allow fewer than six free flavors,
keeping the same gauge fields. Then the free level through $d/2$ has
dimension at least $\dim W_d$. In the six-flavor case
$J(W_d)=\Wick_{m,\le d/2}$.
\end{lemma}
\begin{proof}
Positive definiteness makes $J$ injective. For $E=J(W_d)$ choose
a basis adapted to the intersections with the successive free
levels. Its leading symbols are independent at each weight.
List the weights in increasing order as $h_1,\ldots,h_N$.
Write $H_E(s)$ for the free matrix at time $s$ on this basis.
Lemma~\ref{l:scaling}, applied after multiplying row and column
$i$ by $r^{h_i}$, gives
\begin{equation}
       \lim_{r\downarrow0}\frac{\det H_E(2r)}{\det H_E(r)}
                     = 2^{-2\sum_i h_i}.
 \label{eq:det}
\end{equation}
The leading Gram determinant is strictly positive, and changing
the time from one to two multiplies its rows and columns by
$2^{-h_i}$. This also holds for a subset of the six flavors by
restriction.

The ratio is basis independent. At $r=r_k$ compute it on the basis
$J X_{k,d}$ applied to a homogeneous symbol basis. Equation
\eqref{eq:match} gives the same formula with $h_i$ replaced by
$h_i^0$, the ordered weights of the full six-flavor massless
level. Since a subspace cannot contain more vectors at low weight
than that entire free level, $h_i\ge h_i^0$ for every $i$.
Equality of the sums forces equality term by term. In particular
all vectors of $E$ lie in the stated level. With six flavors its
dimension is exactly $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Assign free representatives to one basis of $W_8$ beginning with
a basis of $W_6$ and extend linearly. Equality of the listed data
on basis elements gives equality on their linear combinations.
If a map was given on the whole space, equality of all reflected
pairings forces that map to agree with the extension by positivity
applied to the difference. Rational positive times suffice by
continuity. Lemma~\ref{l:recover} first applied at level six and
then at eight gives an isomorphism of the two nested spaces with
their conventional free counterparts. Equations
\eqref{eq:two}--\eqref{eq:rank} would give identical ranks, contrary
to Theorem~\ref{th:rank}.
\end{proof}

The preceding theorem allows each individual field to have any
finite number of derivatives. If a common upper bound is given
in advance we can also exclude arbitrarily accurate fits to a
finite data set.

\begin{theorem}[Uniform finite test at bounded weight]\label{th:finite}
Fix a basis as above and a finite weight bound $D$. There is a
finite list of entries of \eqref{eq:two} and \eqref{eq:three} at
rational positions, and an $\eta>0$, such that every assignment to
free singlet polynomials of weight at most $D$ misses at least one
entry by at least $\eta$ in absolute value. The list and $\eta$
work for the ensemble and all specified phases, all coefficients
of the assigned fields and all six nonnegative free masses.
\end{theorem}
\begin{proof}
If this failed, exhaust the countable data by finite lists and fit
the first $n$ entries within $1/n$. Pass to a subsequence on which
the chosen kernels converge in the compact phase space with the
ensemble adjoined as a separate point. Each mass tends to a finite
value or to infinity. Call the latter flavors heavy.

For a fixed basis field decompose its image into Wick monomials
involving a heavy flavor and the remaining light part. These
parts are orthogonal at all positive times by Wick ordering. If
$M$ is the least heavy mass, the heavy diagonal obeys
\begin{equation}
 f_{\rm heavy}(b)\le \ee^{-M(b-a)}f_{\rm heavy}(a)
       \le \ee^{-M(b-a)} f_{\rm all}(a),\qquad 0<a<b .
 \label{eq:large}
\end{equation}
Indeed every term in its creation amplitudes carries at least
one heavy particle. For fixed rational $a$ the last diagonal is
bounded along the fitting sequence. Hence at every positive
rational $b$ the heavy part disappears, including all its
two-point cross entries by Cauchy--Schwarz.

In fixed normal coordinates for the light part through $D$,
the time-one Gram matrix varies continuously and remains positive
definite at the limiting masses. Its smallest eigenvalue is
therefore bounded below on the tail. The light coefficients are
bounded. Take a further subsequence on which they all converge.
The limiting light assignment reproduces all positive-time
two-point data. Even one lost flavor is impossible by
Lemma~\ref{l:recover} at $d=6$, since $1+16\cdot5^2<577$.
Thus there were no heavy flavors. Now every separated triple
also converges by continuity of the free Wick functions at finite
masses. The limiting assignment contradicts
Theorem~\ref{th:main}.
\end{proof}

The number $\eta$ depends on the basis, the chosen system and the
weight bound. This proof supplies neither an experimental error bar
nor a single finite test uniform in unbounded $D$. The order of
the quantifiers is essential.

\section{Relation to the divergence count}\label{sec:count}

Section~109.7 of Ref.~\cite{informal} already gives the divergence
ranks $20$ and $14$ for six flavors with the tensor classes identified.
We record how these numbers follow from the precise candidate
conditions used here. They are different from the correlation ranks
in Theorem~\ref{th:rank}.

\begin{prop}\label{p:count}
Before imposing conservation, the candidate arrays form a
22-dimensional complex space in both cases. The dimensions of the
divergence kernel, including the identity tensor, are two under
$\QCD$ and eight for free fields with arbitrary nonnegative masses.
\end{prop}
\begin{proof}
The $\QCD$ count before conservation can be performed in the
massless symbols by equivariance. For free nonzero masses it is
unchanged by taking the associated graded, since averaging over
the finite symmetry group preserves invariant lifts. We give
the count explicitly.
\begin{itemize}
\item The unit contributes $\delta\one$. Sign changes of individual
axes require each index of a diagonal component to occur evenly.
The gauge terms for $Y_{aa}$ are the sum of curvature squares
containing $a$ and the sum of those avoiding $a$. For $Y_{ab}$,
$a\ne b$, only the sum of $F_{ac}\cdot F_{bc}$ over $c$ survives
sign changes and permutations. Thus the gauge contribution is three.
\item Flavor neutrality allows only diagonal quark bilinears.
Expand the spin matrices in antisymmetrized Clifford products.
With no derivative, a diagonal entry must be scalar, and a
two-form is killed by symmetry in $a,b$. With one derivative, a
diagonal entry needs a vector with the matching derivative index.
Off the diagonal one may pair a vector index with a derivative
index, or use a three-form with the derivative on its third index.
The latter changes sign under $a\leftrightarrow b$. Charge
conjugation selects the relative derivative on the vector.
The summed slash trace is zero at leading weight and is a scalar
multiple of the scalar bilinear at nonzero mass. This leaves the
scalar diagonal, the diagonal stress and the off-diagonal stress
for each flavor.
\end{itemize}
The two stress parts are nonzero. The off-diagonal test was given
in Sec.~\ref{sec:seven}. For the leading diagonal quark term,
take a constant massless bar jet and a nonzero massless column
wave with $q_4\ne0$. Some row pairs nontrivially with
$\gamma_4$ times its spinor. The scalar term has lower weight.
The gauge terms are distinguished by a single nonzero curvature
and by a pair sharing an index. This gives $1+3+6\cdot3=22$.

In the free kernel subtract multiples of the seven stresses to
cancel every off-diagonal entry. Subtract the vacuum constant as
well. For the remaining diagonal array $Y$, conservation gives
$\partial_4Y_{44}=0$. Its reflected two-point function is constant
at positive times and tends to zero at infinity. The latter follows
by dominated convergence in the free mode integral, since the
centered field has no vacuum component and the zero-energy set has
measure zero. Lemma~\ref{l:scaling} gives $Y_{44}=0$. Permutations
give the other components. The seven stresses and the constant
are independent by Sec.~\ref{sec:seven}. Under $\QCD$ the kernel
dimension is exactly two by \eqref{eq:unique}.
\end{proof}
\begin{cor}[A common detector at a single distance]\label{c:detector}
For all sufficiently large fixed $k$ one can specify twenty
level-eight tensor arrays whose divergences in any one fixed
component have a positive definite $20$ by $20$ reflected Gram
matrix at distance one in every specified phase and in the
ensemble. The same list in the massless free theory gives rank
fourteen.
\end{cor}
\begin{proof}
Start in the massless symbols with the six tensors of
\eqref{eq:q}. To these add fourteen diagonal arrays. In the
gauge sector use the diagonal of \eqref{eq:g} and the scalar
array $\delta_{ab}\sum_{A,i,j}:F^A_{ij}F^A_{ij}:$.
For each flavor use the diagonal of \eqref{eq:q} and the
scalar array $\delta_{ab}:\bar\psi_i\psi_i:$. These twenty
arrays are independent modulo the identity tensor, by the
count in Proposition~\ref{p:count}. They contain no off-diagonal
gauge term. Send all their entries through the same map $X_{k,8}$
to obtain $U^1,\ldots,U^{20}$.

A conserved combination must equal $cT+d\delta\one$ by
\eqref{eq:unique}. Test its $12$ entry in the inverse frame
on the gauge component $g_{12}$. The left side vanishes. On
the right, after scaling by $-r_k^4$, the coefficient of $c$
tends to the nonzero reading of $g_{12}$ by
\eqref{eq:stresslimit}. It is therefore nonzero for every
sufficiently large $k$, and $c=0$. Independence modulo the
identity gives zero for every coefficient of the combination.

Fix one such $k$ and take $D_j=\sum_a\partial_a U^j_{a4}$.
A relation among these fourth components would give the
corresponding relation in every component by signed
permutations, since divergence transforms as a vector. Thus
the $D_j$ are independent. In each phase the matrix
$[H_t(D_i,D_j)]_{ij}$ is positive definite by
Lemma~\ref{l:positive}. Continuity of the entries and compactness
give a common positive lower bound for its smallest eigenvalue
at this fixed $k$. In the massless free comparison the first
six divergences vanish. The fourteen diagonal arrays have
independent divergences by the diagonal argument in the proof
of Proposition~\ref{p:count}.

Only separated measurements enter. Explicitly, with
$\sigma_a=1-2\delta_{a4}$,
\[
 H_t(D_i,D_j)=
  -\sum_{a,b}\sigma_a
      \left.\partial_{x_a}\partial_{x_b}
               H_x(U^i_{a4},U^j_{b4})\right|_{x=t}.
\]
The reflection contributes $\sigma_a$ and translation of the
first position contributes the minus sign. This formula follows
by differentiating the conjugation and translation identities
off the diagonal. It gives the same test using only derivatives
of two-point entries at nonzero separation.
\end{proof}

This addresses the request for a physical Gram test in item 3
of the Part VI audit on p.~9 \cite{audit}, conditional on the
archived theorem. The bound just proved can deteriorate with
$k$. It supplies no estimate relative to the small mixing
coefficient in Eq.~(109.2) and no independent proof of the
off-shell reduction in that argument.

\section{What has been verified}\label{sec:scope}

\paragraph{The relation to the formal free fields.}
The Lean comparison starts with actual polarization functions. A
field is recorded by its constant part and its quadratic coefficients
on pairs of Maxwell or Dirac waves, in all orthogonal frames.
The starting expressions are the contraction
$\sum_c F_{ac}\cdot F_{bc}$ and the unsymmetrized relative
derivative bilinears. Take linear combinations, rotations, the
constant and arbitrary total derivatives. The derivative acts by
the sum of the two momenta. The Maxwell trace subtraction and Dirac
symmetrization are performed inside this space.

Here is why this particular calculation applies to the physical
free comparison. Map an expression in these generators to its free
normal product, interpreting total derivatives and rotations in the
usual way. If two expressions have identical formal functions, their
difference has zero constant and zero coefficients on all physical
pairs, including both frequency signs. All color coefficients are
fixed by the contraction. The only possible terms in the mode
expansion are therefore zero. This proves well-definedness. In the
other direction, if the physical image vanishes in the separated
quotient, its positive-time norm vanishes. The two-particle creation
amplitudes must vanish almost everywhere. By continuity at the
nonzero momenta of Sec.~\ref{sec:seven} they vanish on our seven
tests. The same holds for finite linear combinations of polarized
spin states, as used in the Dirac test. No assumption that the
whole formal space injects into a physical theory is needed.

\paragraph{Lean and Nanoda.}
The comparison uses four unchanged review files from
Ref.~\cite{group}. The following are the principal statements in
the accompanying code, in the \code{SingletCheck} namespace.
\begin{itemize}
\item \code{concrete} supplies \code{SeparateStressSectors} on
the evaluated space for any choices of the slots unused by the
candidate predicate. In particular the example choices for the
quotient, adjoint and infinitesimal rotations in that restricted
structure have no physical significance. The results
\code{finite\_degree} and \code{nonconstant} give finite levels
and a nonzero time derivative of each tested component.
\item \code{Realization.separates} transports the seven tests to
any field system with the stated kinematics in which null fields
give zero on those pair tests. It constructs linear probes by
descent and extension. The theorem
\code{massive\_quotient\_exclusion} applies the review's obstruction
and the actual \code{YM.Massive.interacting\_six} to the same fields
and chosen reconstruction. The free mode interpretation in the
previous paragraph is a written argument.
\item \code{Connexions.pair\_strict} proves Lemma~\ref{l:positive}.
The theorem \code{projected\_tensor} proves the conservation step
of Lemma~\ref{l:div} from the two-point transfer identity on
separated pairs. \code{Readout.measured\_rank} proves the
finite-dimensional implication given the symbol dimensions, probe
rank and projection and averaging hypotheses. The analytic passage
to those hypotheses, the Wick calculation and the proof for arbitrary
field assignments are given in this paper. The single-distance detector of
Corollary~\ref{c:detector} is also a written proof.
\end{itemize}
The recorded Lean 4.32.0 kernel replay covers sixteen local modules
and the four review modules. For 37 export roots Nanoda checked
166,997 declarations including dependencies, with
\code{propext}, \code{Classical.choice} and \code{Quot.sound}
as the allowed axioms. The export agrees through the definition
of \code{YM.Massive.Goal} with the frozen reference. These counts
measure the size of proof dependencies. They do not measure the
proportion of this article that has been formalized.

\paragraph{Conclusion.}
The seven tensors settle the conventional free comparison under
the archived stress criterion. The separate rank argument shows
what this means if no field dictionary is supplied. A change to
finite local free singlet Wick polynomials cannot reproduce even
the specified two- and three-point entries. This result leaves open
nonpolynomial or nonlocal encodings, the value of a specified mixed
matrix element in Sec.~109.7 of Ref.~\cite{informal}, and the
separate problem of auditing the estimates used to prove stress
uniqueness. It gives no scattering, mass-gap or confinement theorem.

\paragraph{Verification files.}
L.~Buttigan, \emph{Excluding free Maxwell and Dirac fields in a
six-flavor QCD construction} (verification code, version 1.0.0),
Zenodo, \href{https://doi.org/10.5281/zenodo.25434066}{doi:10.5281/zenodo.25434066}.
The record has public metadata and restricted files. The author can
supply the MIT-licensed ZIP directly. It includes the Lean sources,
Python checks, hashes and replay transcripts. The external proof and
review sources are obtained separately.

\paragraph{Use of AI.}
OpenAI Codex (GPT-6) assisted with the mathematical arguments,
literature search, formalization, computations and preparation of
the manuscript. Most of the text was generated with this assistance.

\licensecredit

\clearpage
\begin{thebibliography}{10}
\bibitem{review}
Yang--Mills group,
\reviewlink{docs/assessment-1.pdf}{\emph{OpenAI massive QCD, assessment}}
(25 November 2026), p.~1, and
\reviewlink{docs/assessment.md}{the accompanying draft assessment}.
\bibitem{group}
Yang--Mills group,
\reviewlink{docs/semantic-tests.md}{\emph{Semantic tests}, Sec.~2},
\reviewlink{checks/StressSpec.lean}{\code{StressSpec.lean}} and
\reviewlink{checks/StressProof.lean}{\code{StressProof.lean}},
revision \code{9b29718} (2026).
\bibitem{archive}
OpenAI, \href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/tree/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7}{\emph{Massive QCD, archived Lean submission}},
revision \code{53f81ca} (2026).
\bibitem{informal}
OpenAI, \sourcevolume, Part VI, November 2026 archive.
\bibitem{audit}
Yang--Mills group, \reviewlink{docs/informal-part-VI-review-r02.pdf}{\emph{The QCD construction, detailed review of Part VI}},
analytic audit, revision 0.2 (15 November 2026). This working
document concerns a separately circulated manuscript. We use
section numbers to compare the versions.
\bibitem{dalla}
M.~Dalla Brida, L.~Giusti and M.~Pepe,
\href{https://arxiv.org/abs/2002.06897}{Non-perturbative definition
of the QCD energy-momentum tensor on the lattice}, JHEP \textbf{04}
(2020) 043.
\bibitem{tanaka}
K.~Tanaka, \href{https://arxiv.org/abs/2212.09417}{Twist-four gravitational
form factor at NNLO QCD from trace anomaly constraints},
arXiv:2212.09417.
\bibitem{kalman}
R.~E.~Kalman, \href{https://doi.org/10.1137/0301010}{Mathematical
description of linear dynamical systems}, J.~Soc. Indust. Appl.
Math. Ser.~A Control \textbf{1}, 152--192 (1963).
\bibitem{fh}
W.~Fulton and J.~Harris,
\href{https://doi.org/10.1007/978-1-4612-0979-9}{\emph{Representation Theory, A First Course}},
Graduate Texts in Mathematics \textbf{129}, Springer (1991).
\end{thebibliography}
\end{document}